\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\mm}{\mathfrak m}
\newcommand{\pp}{\mathrm{pp}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Sub}{\operatorname{Sub}}
\newcommand{\Th}{\operatorname{Th}}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\AAref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{2 January 2027}
\title[Socle points and the unary pp-lattice]{Socle points and the first-order theory of the unary pp-lattice}
\subjclass[2020]{Primary 03C60, 03B25; Secondary 13C05, 06B25}
\keywords{positive primitive formulas, factorization order, chain rings, decidability, Young's lattice}
\hypersetup{pdftitle={Socle points and the first-order theory of the unary pp-lattice},pdfauthor={Santiago Pineda Montoya}}
\thanks{Preprint, version 1.0. \href{https://doi.org/10.5281/zenodo.25910241}{doi:10.5281/zenodo.25910241}. \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\begin{document}
\begin{abstract}
For a nonzero commutative local ring \(R\), the first-order theory of the factorization order of nonzero socle points in modules of finite length is decidable exactly when the embedding dimension is at most one. The pure order of unary positive primitive formulas is decidable exactly when \(R\) is an Artinian chain ring. For commutative Noetherian rings the second criterion becomes being an Artinian principal ideal ring. Among domains of finite character it becomes being a field. For every commutative ring the universal lattice theory is decidable exactly when every maximal localization is a chain ring. Otherwise the universal Horn theory is undecidable. The proof realizes arbitrarily large direct powers as subquotients of one-variable functors. On the distributive side we interpret arithmetic by comparing finite antichains, including over chain rings with zero divisors. For every Dedekind domain other than a field the complete unary lattice theory has the degree of true arithmetic.
\end{abstract}
\maketitle
\tableofcontents

\section{Two orders and two thresholds}
Throughout, \(R\) is a commutative ring with identity and modules
are unital. For a fixed structure \(D\), \(\Th(D)\) is the set of
first-order sentences true in \(D\). Decidability means existence
of an algorithm for this set, with the structure fixed.
A positive primitive (pp) formula is an existentially quantified
finite conjunction of homogeneous linear equations over the ring.
A unary pp formula \(\varphi(x)\) has one free module variable.
Write \(L_R=\pp_R^1\) for the lattice of these formulas modulo
equivalence on all modules, ordered by implication. On a module
\(M\), its elements give submodules \(\varphi(M)\).
Meet is intersection and join is sum. In particular the join of
\(\varphi\) and \(\psi\) is represented by
\[
 \exists y\,\exists z\;(x=y+z\ \land\ \varphi(y)\ \land\ \psi(z)).
\]
For a nonzero local ring \(R\) with maximal ideal \(\mm\) and
residue field \(k=R/\mm\), let \(P_R\) have representatives
\[
             0\ne i:k\longrightarrow M,\qquad \ell_R(M)<\infty .
\]
Here \(\ell_R\) denotes composition length. Write \(i\le j\) if
some homomorphism of targets takes \(i\) to \(j\), and identify \(i,j\)
when both \(i\le j\) and \(j\le i\). A mark \(i\) is determined by
the nonzero vector \(i(1)\in\soc M=\{m\in M:\mm m=0\}\), and every
such vector occurs. All finite lengths are allowed in a single order.
Reversing the factorization convention gives the same decision
problem by reversing the order relation in sentences.
The basic languages consist of order alone. Neither formulas nor
modules are named by constants. When we use the lattice language
we mean the two operations \(\wedge,\vee\) without named bounds.
Both operations are first-order definable in any lattice order.

A \emph{chain ring} is a nonzero ring whose ideals are linearly
ordered by inclusion. It is local since two distinct maximal ideals
would be incomparable. The embedding dimension of a local ring is
the dimension of its cotangent space \(\mm/\mm^2\) over \(k\).

\begin{theorem}\label{main}
For a local ring \(R\), set \(d=\dim_k\mm/\mm^2\), possibly infinite.
\begin{enumerate}
\item \(\Th(P_R)\) is decidable if and only if \(d\le1\).
\item \(\Th(L_R)\) is decidable if and only if \(R\) is an Artinian chain ring, that is, an Artinian local ring with linearly ordered ideals.
\end{enumerate}
For an arbitrary commutative Noetherian ring \(R\), the theory of \(L_R\) is decidable if and only if \(R\) is an Artinian principal ideal ring. For a domain of finite character, meaning that each nonzero element lies in only finitely many maximal ideals, the theory of \(L_R\) is decidable if and only if \(R\) is a field.
\end{theorem}

The two criteria already differ on a discrete valuation ring. Finite-length modules see an increasing sequence of socle heights. A unary formula can record both a divisibility condition and an annihilator. In this case the finite sets of incomparable pairs, with a definable comparison of their sizes, suffice for arithmetic. In a different direction, if \(d\ge2\), two independent classes in the cotangent space provide subspace lattices of arbitrarily large ranks. A uniform interpretation of linear groups then applies over every residue field, including the field of two elements.

The universal fragment in the lattice language has its own threshold.
A universal sentence is the universal closure of a quantifier-free
formula. A universal Horn sentence is a conjunction of universally
closed implications from finite conjunctions of equations to an
equation or to falsity. In the order language \(\exists\forall\)
denotes an existential block followed by a universal block and a
quantifier-free matrix. For every commutative ring, decidability of this fragment for \(L_R\) is equivalent to distributivity of \(L_R\), or equivalently to \(R\) being arithmetical. The latter means that every localization at a maximal ideal is a chain ring. The equivalence between pp-distributivity and this ring condition is due to Puninskii \cite[Proposition]{Pun}. The decision result and the transfer to a single variable are proved below. Sections~\ref{sec:power}--\ref{sec:local} give the two independent constructions with marked modules. Sections~\ref{sec:chain} and~\ref{sec:global} treat the arithmetic of distributive lattices. The finite specialization argument in Section~\ref{sec:univ} completes the universal classification and the nonchain branch of Theorem~\ref{main}.

We write \(\N=\{0,1,\ldots\}\) and use \emph{true arithmetic} for
the theory of \((\N,0,1,+,\times)\). When two theories have the same
Turing degree, each is decidable with an oracle for the other. A
many-one reduction is a computable transformation of inputs that
preserves both positive and negative answers.

\paragraph{Related work.}
The description of pp formulas by pointed finitely presented modules and functors is classical \cite[Chs.~8, 12]{Prest}. A substantial body of decidability results concerns the common module theory, where one inputs a sentence in the module language. For example, see \cite{GLPT} for Pr\"ufer domains and for the two-parameter normal forms in the B\'ezout case. In the present problem the quantified variables range over classes of formulas. The undecidability reduction uses the group problem of Bridson and Wilton \cite{BW} and the frame method from modular lattice theory, as in Herrmann, Tsukamoto and Ziegler \cite{HTZ}. For the converse reduction one must account for every assignment in a fixed lattice. We do this by specialization to finite abelian groups. The arithmetic construction is related to Wires' interpretation in Young's lattice \cite{Wires}. Our parameter orders can have zero divisors, missing corners, or dense chains. The proof gives explicit formulas comparing antichains in those orders.

\section{Direct powers in one variable}\label{sec:power}
Let \(\mathcal C\) be a small additive category, and work in additive covariant functors to abelian groups. We always pass to a skeleton if needed. Write \(h_X=\Hom_{\mathcal C}(X,-)\) and \(L(U)\) for the inclusion order of finitely generated subfunctors of \(U\). Finite generation means being an image of one representable, since finite sums are allowed. Finite joins are sums. The subfunctor generated by \(x\in U(X)\) evaluates at \(Y\) as the image of \(f\mapsto U(f)x\).

For \(P_R\) use modules of finite length and \(U=\Hom_R(k,-)\). Evaluation on the second marked module shows that \(i\le j\) exactly when the subfunctor generated by \(j\) is contained in that generated by \(i\). Thus \(L(U)\) is the opposite of \(P_R\) with a bottom element adjoined. The intersection of two nonzero subfunctors here is nonzero. In fact, pushing out two nonzero maps from \(k\) along one another gives a common nonzero composite, since monomorphisms are preserved by pushout in modules. For \(L_R\), take finitely presented modules and the forgetful functor. A finite system of homogeneous linear equations in a free variable and existential variables presents a module with distinguished generator for the free variable. Its possible images give exactly the formula. Conversely express a marked element in finite generators and impose the relations as existential equations. Such a pointed module \((M,x)\) is called a free realization of the formula when its possible images give exactly the solutions on every module. To test whether \((M,x)\) implies the class represented by \((N,y)\), evaluate the latter on the mark \(x\) itself. This requires a map \(N\to M\) sending \(y\) to \(x\), and composition shows this condition suffices for implication on all modules. Thus testing on finitely presented modules suffices. This proves \(L_R\simeq L(U)\) in that case.

In both applications \(U=h_C\) is representable, by \(C=k\) or \(C=R\) respectively. Both categories have finite direct sums and cokernels. For finitely
presented modules a cokernel is obtained by adding the images of a
finite generating set of the source to the relations of the target. Thus the intersection of two finitely generated subfunctors of a representable is finitely generated. Indeed, for two maps \(C\to X_i\), the image of the representable of their pushout is the intersection of their images in \(h_C\). Sums and intersections in \(L(U)\) are
therefore computed pointwise. In the socle application their restrictions
to the nonzero part are again lattice operations by the pushout argument.
Consequently this part and its dual \(P_R\) are lattices as well.

\begin{lemma}\label{power}
Suppose \(\mathcal C\) has cokernels and \(U=h_C\).
Let \(x_1,\ldots,x_r:C\to X\) be marks, \(r\ge1\), \(P=h_X\), and put
\[
 e:P^r\longrightarrow U,\qquad e(f_1,\ldots,f_r)=\sum_i f_i x_i,
 \qquad K=\ker e,\qquad H=\sum_i \operatorname{pr}_i K .
\]
Then \(H\) is a finitely generated subfunctor of \(P\), and there is a natural isomorphism
\[
 T/B \simeq \mathcal Q^r,\qquad
 T=e(P^r),\quad B=e(H^r),\quad \mathcal Q=P/H ,
\]
with \(B,T\in L(U)\). If every relation \(\sum_i f_i x_i=0\) at \(X\) has every coefficient \(f_i\) in a fixed proper additive subgroup of \(\End(X)\), then \(\mathcal Q(X)\ne0\).
\end{lemma}
\begin{proof}
At \(Y\) a tuple in the kernel is a map \(X^r\to Y\) whose composite
with the column map \(C\to X^r\) of entries \(x_i\) is zero. Thus
the kernel is represented by the cokernel of that column map.
Projection and finite sum preserve finite generation. In particular
\(H\), the image of \(K^r\to P\) sending \((k_i)_i\) to
\(\sum_i \operatorname{pr}_i(k_i)\), is finitely generated, as are \(T\) and \(B\). Pointwise
\(e^{-1}(B)=H^r+K=H^r\) since \(K\subseteq H^r\).
The first isomorphism theorem now gives the displayed quotient.
The hypothesis places \(H(X)\) inside a proper subgroup of \(P(X)\),
so the quotient at \(X\) is nonzero.
\end{proof}

For instance the hypothesis holds if the \(x_i\) are independent in \(Y/JY\), where \(\End(X)\) is local, \(Y\) is the left \(\End(X)\)-submodule of \(\Hom(C,X)\) generated by them and \(J\) is the Jacobson radical of \(\End(X)\). Indeed reducing a relation modulo \(JY\) forces each coefficient to be zero over \(\End(X)/J\). In the nonlocal construction of Section~\ref{sec:local} we check the same condition on the images of the coefficients after localization.

\begin{corollary}\label{coordinates}
Suppose \(\mathcal Q(X)\ne0\). Inside \([B,T]\) one can realize the coordinate summands of \(\mathcal Q^r\), their sums and the graphs of permutations between equally sized coordinate blocks. If \(\mathcal Q\) takes values in \(k\)-spaces for a field \(k\) whose scalars lift to natural scalar maps on \(P\) preserving \(H\), this interval contains a sublattice isomorphic to \(\Sub_k(k^r)\).
\end{corollary}
\begin{proof}
For any matrix with integer entries \(A\) of size \(r\times s\), the preimage in \(T\) of \(A \mathcal Q^s\) is \(B+e(A P^s)\), hence belongs to \(L(U)\). This includes the coordinate sums and signed graphs stated above. The same proof applies to a matrix over \(k\) by lifting each entry. A subspace \(V\le k^r\) then gives the subfunctor \(V\otimes_k \mathcal Q\) of \(\mathcal Q^r\). These subfunctors preserve sums and intersections by exactness over \(k\), and evaluation at \(X\) reflects inclusions because \(\mathcal Q(X)\ne0\). Inverse image in \(T\) preserves both lattice operations.
\end{proof}

In particular, this construction needs neither a finite presentation of the radical of \(P\) nor the existence of an almost split morphism. The copy of the subspace lattice may be a proper sublattice of the interval.

\section{Uniform tests for nontrivial finite quotients}\label{sec:frame}
We spell out the logical reduction, including its converse. The input is a finite presentation of a group \(G\). By Bridson and Wilton \cite[Theorem A]{BW}, it is undecidable whether \(G\) has a nontrivial finite quotient. This is equivalent, for any fixed field, to existence of a nontrivial finite-dimensional linear representation. In one direction take the permutation matrices of the regular action of a nontrivial finite quotient. In the other, the image is finitely generated and linear, hence residually finite by Mal'cev's theorem. One can also see the last step by reducing the ring generated by the matrix entries of the generators and their inverses modulo a maximal ideal after inverting a nonzero entry of \(g-1\) for some nonidentity image \(g\). Residue fields of maximal ideals of finitely generated rings over \(\Z\) are finite.

Work in the subobject lattice of an abelian group, a vector space or an additive functor to abelian groups. An interval is the subobject lattice of the corresponding quotient. In a chosen interval, with relative endpoints \(0,1\), take three subobjects \(A_1,A_2,A_3\) whose join is \(1\), satisfying
\[
 A_1\wedge A_2=0,\qquad (A_1\vee A_2)\wedge A_3=0.
\]
A common complement to \(A_i,A_j\) in \(A_i\vee A_j\) is a subobject meeting each in \(0\) and joining each to \(A_i\vee A_j\). It is the signed graph \(G_{ij}(f)=\{x-f(x):x\in A_i\}\) of an isomorphism between them. Indeed projection on each coordinate is an isomorphism. Reading the graph backwards inverts the map. For three distinct indices,
\begin{equation}\label{graph}
 G_{ik}(gf)=(G_{ij}(f)\vee G_{jk}(g))\wedge (A_i\vee A_k).
\end{equation}
The middle coordinate cancels exactly when the second input is \(f(x)\). This is a frame calculation of the kind used in \cite{HTZ}.

Choose graphs of \(u:A_1\to A_2\) and \(v:A_2\to A_3\). Graphs from the first to the second block encode \(\operatorname{Aut}(A_1)\) by \(f\mapsto u^{-1}f\). The identity is \(u\). To compute the product represented by \(gu^{-1}f\), form successively \(vg,(vg)u^{-1},((vg)u^{-1})f\), then postcompose with \(v^{-1}\). Every use of \eqref{graph} has distinct indices. Introduce unknowns for inverse generators and require both products to be the identity. Encode the relators by terms. Write \(U_0=G_{12}(u)\) and let \(U_j\) be the graph assigned to generator \(j\). The single inequation
\[
              U_0\wedge U_1\wedge\cdots\wedge U_s\ne U_0
\]
on graph elements asserts nontriviality, since containment between two such graphs implies equality. An empty generating set gives a constantly false test. All complement conditions and interval bounds are lattice equations. Relative endpoints may themselves be variables, so no constants are needed.

Suppose the construction in Lemma~\ref{power} gives \(\mathcal Q^r\) for arbitrarily large \(r\), with \(\mathcal Q\ne0\) allowed to vary. For a nontrivial finite quotient of order \(m\), choose \(r\ge 3m\) and restrict to the interval from \(B\) to the inverse image of the first \(3m\) coordinates. Use three blocks of \(m\) and the permutations from the regular action. Corollary~\ref{coordinates} lifts the graphs and coordinate subobjects to our lattice. All the equations hold pointwise in the quotient \(\mathcal Q^{3m}\). Evaluation at a nonzero value of \(\mathcal Q\) detects nontriviality. Thus existence of a nontrivial finite quotient implies solvability of this system of equations and one inequation.

In the converse direction, evaluation preserving the equations and the inequation inside the subgroup lattice of a finite abelian group or the subspace lattice of a finite-dimensional vector space suffices. The graphs then give a nontrivial homomorphism to a finite automorphism group or to a linear group, respectively. We establish the required evaluation separately in the two applications. Negating the existential test yields a universal Horn sentence. In the pure order, term values can be existentially named and certified by universal tests for least upper and greatest lower bounds. Thus the positive test uses just one existential block followed by one universal block, without parameters.

\section{The local calculation and its global witnesses}\label{sec:local}
We use the following form of Nakayama's lemma. Over a commutative local ring, for a finitely generated module \(M\) and a nonunit \(a\), the map \(1-af\) is an automorphism for every endomorphism \(f\). Indeed it is surjective by Nakayama. A surjective endomorphism of a finitely generated module over a commutative ring is invertible by applying the determinant trick to \(M=tM\), with \(t\) acting as the endomorphism.

\subsection{Two independent generators}
For \(n\ge1\) let \(V=k^n,\ W=k^{n+1}\) and use the maps
\[
        A e_i=f_i,\qquad B e_i=f_{i+1}\qquad(1\le i\le n).
\]
Here \(e_i\) and \(f_i\) are the standard bases of \(V\) and \(W\),
respectively. The only pairs of linear maps \(C:W\to W\), \(D:V\to V\) satisfying \(CA=AD,\ CB=BD\) are \(D=a1_V,\ C=a1_W\). In fact \(AD e_{i+1}=BD e_i\) for \(i<n\). The next column is the previous column shifted down with zero at the start, and the previous last entry must vanish. Iterating leaves only the first entry of the first column free. The images of \(A,B\) span \(W\), so \(C\) is also forced. Equivalently, \(\operatorname{diag}(D,D)\) preserves the kernel of \([A\ B]\) exactly for scalar \(D\).

Assume \(d\ge2\). Pass to a quotient \(S\) of \(R/\mm^2\) killing a vector space complement to two independent directions, so its radical \(J\) has basis \(x,y\) and \(J^2=0\). Write \(JS^n=V\oplus V\) using that basis. Take
\[
         X=S^n/\ker[A\ B],\qquad \ker[A\ B]\subset JS^n .
\]
There is no splitting assumption on \(S\to k\). Its module \(X\) has top \(V\), radical \(W\), and multiplication by \(x,y\) from top to radical given by \(A,B\). Since \(A\) is injective on \(V\), a vector killed by \(J\) has
zero image in \(V\). Conversely \(J^2=0\) gives \(JW=0\). Thus
\(\soc X=W\). Each endomorphism induces one of the scalar pairs just computed.
Every scalar is induced by multiplication by a lift to \(S\).
Those endomorphisms inducing zero form a square-zero ideal since
they kill \(W\) and map into \(W\). Thus \(\End_R X\) is local with residue \(k\). Choose any \(r\le n+1\) independent vectors in \(W\).
Regard the vectors as marks \(k\to X\). Every relation among them with endomorphism coefficients has all coefficients acting trivially on \(W\), by the scalar calculation. The resulting subgroup of coefficients is proper because the identity acts nontrivially. The hypothesis of Lemma~\ref{power} holds. Moreover \(\mm P\subseteq H\), since multiplying a single component by an element of \(\mm\) gives a relation. Hence \(\mathcal Q\) takes values in \(k\)-spaces, with scalars lifted from \(R\). Corollary~\ref{coordinates} places all finite-dimensional subspace lattices over \(k\) inside the opposite socle order with a bottom adjoined. To work entirely in the nonzero part take one extra coordinate and replace every subspace \(V'\) by its direct sum with the new coordinate line. All the resulting elements are strictly above \(B\) and hence nonzero.

Conversely, any finite list of elements of this opposite order satisfies exactly the same finite diagram of lattice equations and inequations as some subspaces of a single finite-dimensional \(k\)-space. Choose a finite-length module witnessing each required inequation and take their direct sum. Evaluation commutes with finite sums and lattice operations, and the socle of that module has finite dimension over \(k\). If there are no inequations one may instead take all variables equal to the zero subspace in dimension one. Taking annihilators dualizes finite-dimensional subspace lattices. This proves that in the language \(\{\wedge,\vee\}\) both \(P_R\) and its opposite have the common universal theory of the lattices \(\Sub_k(k^r)\), \(r\ge1\). By Section~\ref{sec:frame} the universal Horn theory is undecidable, as is the \(\exists\forall\) fragment of the pure order. Its existential fragment is decidable because every finite poset embeds by principal downsets into a finite Boolean order and hence into a coordinate sublattice. One can enumerate the partial orders and assignments on at most the number of variables.

\subsection{Localizing the endomorphism coefficients}
For the unary pp version suppose some maximal localization \(R_{\mathfrak p}\) is not a chain ring. Choose \(x,y\in R\) whose principal ideals there are incomparable. This is possible by taking one element in each difference of two incomparable ideals and clearing denominators. Define a finitely presented module over the original ring by
\[
   X=R^n/\langle ye_i-xe_{i+1}:1\le i<n\rangle .
\]
Write \(S=R_{\mathfrak p}\), \(\mathfrak n=\mathfrak pS\), \(k=S/\mathfrak n\), and \(I=(x,y)S\). The classes of \(x,y\) form a basis of \(I/\mathfrak n I\) since any dependence would give a relation with a unit coefficient. The top \(X_{\mathfrak p}/\mathfrak n X_{\mathfrak p}\) is \(k^n\), since \(x,y\) are nonunits in \(S\). Its layer \(IX_{\mathfrak p}/\mathfrak n IX_{\mathfrak p}\) is the quotient of \(k^n\oplus k^n\) by the \(n-1\) displayed independent relations. It identifies with \(W\) via \([A\ B]\), with \(x,y\) inducing \(A,B\). For an endomorphism of \(X\), let \(D\) be its action on the
localized top and \(C\) its action on this layer. Multiplication by
\(x,y\) commutes with the endomorphism, giving \(CA=AD\) and \(CB=BD\).
Thus \(D\) is scalar by the preceding calculation. In any relation \(\sum f_i(e_i)=0\), reduction there makes every scalar zero. The kernel of the top action is a proper additive subgroup of \(\End_R(X)\), since the identity survives. Lemma~\ref{power} now applies to these \(n\) marks in \(X\). This proof uses no condition on \(\mathfrak n/\mathfrak n^2\).

The construction supplies the forward direction of the test in Section~\ref{sec:frame} for \(L_R\). The converse for arbitrary commutative \(R\) is proved in Section~\ref{sec:univ}.

\subsection{One direction}
Return to a local ring and suppose \(d\le1\). Choose \(t\in\mm\) with \(\mm=(t)+\mm^2\), allowing \(t=0\). Multiplication gives \(\mm^j=(t^j)+\mm^{j+1}\). Every finite-length module is killed by some \(\mm^a\), by a composition series. In each \(R/\mm^a\) all nonzero elements are powers of \(t\) times units, since the filtration terminates. This is an Artinian chain ring, possibly a field. The usual diagonal reduction of a finite presentation works by choosing an entry dividing all others, clearing its row and column and repeating. Each finite-length module is finitely presented over this Artinian quotient since it is finitely generated and the quotient is Noetherian. The module splits into cyclic blocks \(R/\mm^j\) of lengths \(j\) with nonzero \(j\)-th layer \(\mm^{j-1}/\mm^j\).

For a socle point take the least length \(h\) among blocks with nonzero mark. Projection and rescaling take it to the standard mark \(t^{h-1}\) on that block. Conversely send the generator into each marked block of length \(j\) by a suitable unit times \(t^{j-h}\). The marked block of length \(h\) maps to the one of length \(j\) exactly for \(h\le j\). Indeed, if \(h>j\), multiplication by \(t^{h-1}\) vanishes on the target and the nonzero mark cannot be preserved. The possible lengths are an initial segment of the positive integers. Its theory is decidable, for example by Presburger arithmetic in the infinite case. If \(d=0\) there is just one class. This proves part (1) of Theorem~\ref{main}.

For an Artinian chain ring there are only finitely many blocks. A subfunctor of the forgetful functor takes on each block a submodule, necessarily one of its finitely many ideals. Additivity determines the whole subfunctor, so \(L_R\) is finite. The remaining local case is treated in the next section.

For the cyclic order description below compare \cite[Section~3.2]{Gregory}. We give the order calculation with explicit annihilator coordinates, including the case of zero divisors.
\section{Arithmetic in the pp lattice of a non-Artinian chain ring}
\label{sec:chain}

Here \(R\) is a nonzero commutative chain ring, so its ideals are linearly
ordered by inclusion. Write \(\mathfrak m\) for its maximal ideal.
Zero divisors are allowed. The argument in this section uses finite
antichains of join-irreducibles.
It produces a single interpretation of the standard natural numbers,
even when the rectangles used to compare antichains have no common
infinite ambient rectangle.

\begin{theorem}\label{thm:chain}
If \(R\) is Artinian, \(L_R\) is finite. Otherwise the pure order of
\(L_R\) uniformly interprets \((\mathbb N,0,1,+,\times)\) without parameters.
\end{theorem}

\subsection{Cyclic realizations and finite supports}

For \(M\) finitely presented and \(x\in M\), denote by \([M,x]\) the element
of \(L_R\) whose value at \(N\) is
\(\{f(x):f\in\operatorname{Hom}_R(M,N)\}\).
A nonzero element \(j\) is \emph{join-irreducible} if
\(j=a\vee b\) forces \(j=a\) or \(j=b\). It is \emph{join-prime}
if \(j\le a\vee b\) forces \(j\le a\) or \(j\le b\), a condition
implying join-irreducibility. Let \(J\) be the set of nonzero
join-irreducibles of \(L_R\). Both conditions are definable in
the pure order because the least element and joins are definable.

\begin{lemma}\label{lem:chain-pairs}
Every element of \(L_R\) is a finite join of join-primes. The elements
of \(J\) are exactly the classes \([R/cR,r+cR]\) with \(r\notin cR\).
The assignments
\[
 X_j=rR,\qquad B_j=(cR:r)=\{s\in R:rs\in cR\},
 \qquad j=[R/cR,r+cR]
\]
are well defined on these classes and satisfy
\begin{equation}\label{eq:chain-order}
 j\le j'\quad\Longleftrightarrow\quad
 X_j\subseteq X_{j'}\ \text{and}\ B_j\supseteq B_{j'} .
\end{equation}
The first coordinate is a nonzero principal ideal. The second is a
proper ideal containing \(\operatorname{ann}(r)\) and is principal
whenever the containment is strict. Every pair of principal ideals
\((X,B)\) with \(B\ne R\) and \(XB\ne0\) occurs.
\end{lemma}

\begin{proof}
In a finite presentation matrix one may choose an entry generating
the largest principal ideal among the entries. It divides every entry.
Moving it to the first position and clearing the first column and row
by elementary operations reduces the problem to a smaller matrix.
Consequently every finitely presented module is a finite direct sum of
cyclic modules \(R/cR\), allowing \(c=0\). This is the usual
diagonalization argument for chain rings. The free realization of a
pp formula therefore decomposes its class into a finite join of classes
of marked cyclic modules.

Such a nonzero cyclic class is join-prime. If it is below a join
of two pp formulas, evaluation at \(R/cR\) puts its mark in the sum of
two submodules. These are submodules because multiplication by any
scalar is an endomorphism. They are comparable since \(R/cR\) is
uniserial, meaning that its submodules are linearly ordered.
One of the two values contains the mark and hence the
corresponding pp formula dominates its class. This also proves that
the listed classes exhaust \(J\).

For a nonzero mark, \(cR\subsetneq rR\), so write \(c=rb\).
Then \(B_j=bR+\operatorname{ann}(r)\). If \(c\ne0\), we have
\(b\notin\operatorname{ann}(r)\), whence \(B_j=bR\). If \(c=0\),
then \(B_j=\operatorname{ann}(r)\), which need not be principal.
For principal \(X=rR\) and \(B=bR\) with \(XB\ne0\) and \(B\ne R\),
taking \(c=rb\) realizes the pair. Indeed, \(r\in rbR\) would give
\(r(1-bu)=0\) for some \(u\in R\), contrary to \(r\ne0\).

The comparison \(j\le j'\) means that there is a map \(R/c'R\to R/cR\)
sending \(r'+c'R\) to \(r+cR\). It forces \(r\in r'R+cR\), and hence
\(rR\subseteq r'R\) since \(cR\subsetneq rR\) and the ideals are
comparable. It also forces inclusion of annihilators in the indicated
direction. Conversely, write \(r=r's\) and \(c'=r'b'\).
The second inclusion gives \(b'\in B_j\), so \(c's=rb'\in cR\).
Sending \(1\) to \(s+cR\) gives the required map.
Applying the comparison in both directions proves well-definedness.
\end{proof}

For \(a\in L_R\), put
\[
 F(a)=\{j\in J:j\le a\text{ and there is no }j'\in J
                  \text{ with }j<j'\le a\}.
\]
Membership in \(F(a)\) is first-order definable. In a finite
decomposition into join-primes every \(j\in J\) below \(a\) lies below
one of the terms. Deleting redundant terms therefore leaves precisely
\(F(a)\), a finite antichain with join \(a\). Conversely every finite
antichain in \(J\) is the support \(F(a)\) of its join. In particular,
\(F(0)=\varnothing\). In the Artinian case the chain of ideals has
only finitely many members, since \(R\) has finite length. It follows
that \(J\) and \(L_R\) are finite.

\begin{remark}\label{rem:chain-enumeration}
More precisely, if \(R\) has length \(e\), the number of elements of
\(L_R\) with support of size \(s\) is \(\binom{e+1}{2s}\). Indeed,
choosing a generator \(t\) of \(\mathfrak m\) (zero for a field),
the pairs are \((t^iR,t^jR)\) with \(i\ge0,\ j\ge1,\ i+j\le e\).
Equality \(i+j=e\) corresponds to the annihilator coordinate.
In a support, arranging the exponents \(i_1<\cdots<i_s\) gives
\(j_1<\cdots<j_s\) as well. The list
\[
 i_1,\ldots,i_s,e+1-j_s,\ldots,e+1-j_1
\]
is a strictly increasing list in \(\{0,\ldots,e\}\), and every
such list of even length occurs uniquely. In particular
\(\lvert L_R\rvert=2^e\).
\end{remark}

\subsection{Codes with margins}

Assume henceforth that \(R\) is not Artinian. We use the ideal
coordinates only to verify formulas in the order language. No
coordinate or orientation is named.

For incomparable \(p,q\in J\), after interchanging the names if
necessary,
\[
 X_p\subsetneq X_q,\qquad B_p\subsetneq B_q.
\]
Their meet in \(J\) exists and has coordinates \((X_p,B_q)\).
Indeed, writing \(X_p=r_pR\) and \(X_q=r_qR\), we have
\[
 B_q\supsetneq B_p\supseteq\operatorname{ann}(r_p)
       \supseteq\operatorname{ann}(r_q).
\]
Thus \(B_q\) is principal, \(X_pB_q\ne0\), and the claim follows
from Lemma~\ref{lem:chain-pairs}. We denote this meet by
\(p\wedge_J q\), defined by bounds in \(J\). Along any antichain,
the increasing inclusion orders of the two coordinates agree.
For a third point \(s\) of that antichain, the condition
\(p\wedge_J q\le s\) says precisely that \(s\) lies between \(p\)
and \(q\) in this linear order.

Call \(a\in L_R\) a \emph{code} if there are two distinct points
\(p,q\in J\setminus F(a)\) such that \(F(a)\cup\{p,q\}\) is an
antichain and \(p\wedge_J q\le s\) for every \(s\in F(a)\).
We call \(p,q\) margins. This is a first-order condition. In particular, \(p\wedge_J q\)
is specified by quantifying a point of \(J\) below \(p,q\) and above
all their lower bounds in \(J\). Every subset of \(F(a)\) is itself
the support of a code with the same margins, by taking its join.

\begin{lemma}\label{lem:chain-margins}
For every code \(a\), all \(B_s\) with \(s\in F(a)\) are principal,
and \(X_s B_{s'}\ne0\) for all \(s,s'\in F(a)\).
For every \(n\ge0\) there is a code with exactly \(n\) points in its
support.
\end{lemma}

\begin{proof}
One margin, say \(p\), has both ideals strictly smaller than the
corresponding ideals of every point of the support. Thus
\(B_{s'}\supsetneq B_p\supseteq\operatorname{ann}(r_p)
\supseteq\operatorname{ann}(r_s)\). This gives the two assertions
about the coordinates.

For every positive \(N\) we have \(\mathfrak m^N\ne0\).
Otherwise the filtration by powers of \(\mathfrak m\) would have
finite length, since each successive quotient is a vector space
over \(R/\mathfrak m\) with linearly ordered subspaces and therefore
has dimension at most one. Choose a nonzero product of \(N\) elements
of \(\mathfrak m\), and let \(t\) be a factor whose principal ideal
contains those of all the factors. Then \(t^N\ne0\). The ideals
\(t^iR\) for \(1\le i\le N\) decrease strictly, since
\(1-tu\) is a unit for every \(u\in R\). With \(N=2(n+2)\), the
pairs \((t^iR,t^iR)\) for \(1\le i\le n+2\) form an antichain in \(J\).
Its two extreme points serve as margins for the join of the other
\(n\) points.
\end{proof}

\subsection{Comparing sizes across rectangles}

A \emph{rectangle} in \(J\) is specified by \(l,h,u,v\in J\), where
\(u,v\in[l,h]_J\), such that \([l,u]_J\) and \([l,v]_J\) are chains
and the map
\[
 [l,h]_J\longrightarrow [l,u]_J\times[l,v]_J,\qquad
 z\longmapsto (z\wedge_J u,z\wedge_J v)
\]
is an order isomorphism. We require the two meets to exist for every
\(z\) in the interval. This test is first order. It asserts existence
and uniqueness of a preimage for every pair of points on the two
axes, and preservation and reflection of order. Degenerate rectangles
are allowed. Denote these projections by \(\pi_1,\pi_2\).

For arbitrary \(a,c\in L_R\), write \(E_1(a,c)\) if there is a
rectangle containing \(F(a)\cup F(c)\) and there is \(d\in L_R\)
whose support lies in that rectangle and satisfies
\[
 \pi_1 F(d)=\pi_1 F(a),\qquad
 \pi_2 F(d)=\pi_2 F(c).
\]
These equalities of images are definable by testing membership on
each axis. Both projections are injective on every antichain in the
rectangle. Consequently \(E_1(a,c)\) always implies
\(|F(a)|=|F(c)|\). Conversely, if these sizes agree and the two
supports lie in a common rectangle, the decreasing bijection from
\(\pi_1 F(a)\) to \(\pi_2 F(c)\) gives an antichain in that rectangle.
It is the support of a suitable \(d\).

\begin{lemma}\label{lem:chain-size}
On codes the parameter-free formula
\[
 E(a,b)\quad\Longleftrightarrow\quad
 \exists c\in L_R\ \big(E_1(a,c)\land E_1(b,c)\big)
\]
expresses \(|F(a)|=|F(b)|\).
\end{lemma}

\begin{proof}
The forward implication holds by injectivity of the projections.
Suppose that the common size is \(n>0\).
From the first coordinates of \(F(a)\cup F(b)\), take the \(n\)
largest distinct ideals under inclusion. Do the same with the second
coordinates, again using inclusion. Both lists exist because each
projection is injective on each of the two supports. Pair the two
lists in increasing order. The least ideal in each list contains
the corresponding least ideals from both original supports.
By Lemma~\ref{lem:chain-margins}, all the selected ideals are
principal and every product between the two lists is nonzero.
Indeed each of the two minima contains the corresponding minimum
from \(F(a)\), and the product of those original minima is nonzero
even when they are considered as independent coordinates.
Hence the new pairs give an antichain \(C=F(c)\) in \(J\).

Consider the coordinates of \(F(a)\cup C\).
Let \(X_-,X_+\) and \(B_-,B_+\) be their respective minima and maxima
under inclusion. We have \(X_-B_-\ne0\), since both minima are those
of \(F(a)\). In \(J\), the interval with endpoints
\[
 (X_-,B_+),\qquad (X_+,B_-)
\]
is the full product of the chains of principal ideals between the
corresponding bounds, the second ordered by reverse inclusion.
Indeed, every pair in these bounds has nonzero product and occurs
by Lemma~\ref{lem:chain-pairs}. No point of the interval can have a
nonprincipal second coordinate, since a second coordinate equal to
the annihilator of the first generator would give zero product.
Taking the other two corners as \(u,v\) verifies the rectangle test.
It follows that \(E_1(a,c)\) holds. The same argument with \(b\) gives
\(E_1(b,c)\). The auxiliary element \(c\) need not be a code.
For \(n=0\), use the empty support and a one-point rectangle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chain}]
The interpreted domain is the set of codes modulo \(E\).
Lemmas~\ref{lem:chain-margins} and~\ref{lem:chain-size} identify it
bijectively with \(\mathbb N\) by support size. Zero and one are
given by the empty and singleton supports. To express \(a+b=c\),
ask for a partition of \(F(c)\) into the supports of two codes
\(E\)-equivalent to \(a,b\), respectively.

For multiplication, if either factor is zero require \(c\) to be zero.
Otherwise require \(F(c)\ne\varnothing\) and choose margins \(p,q\)
for \(c\). Order \(F(c)\) starting from the side of \(p\) by
\[
 s\preccurlyeq t\quad\Longleftrightarrow\quad
 s=t\ \text{or}\ p\wedge_J t\le s.
\]
By the betweenness computation this is a linear order. Ask for a
subset of block starts containing the first point and coded by a
support \(E\)-equivalent to \(a\). For every start \(s\), require
that the set of points \(t\) with \(s\preccurlyeq t\) and no further
start in \((s,t]\) be the support of a code \(E\)-equivalent to \(b\).
More explicitly, if \(d\) codes the starts, define
\[
 B_{c,d}(s,t)\ \Longleftrightarrow\
 t\in F(c)\ \land\ s\preccurlyeq t\
 \land\ \neg\exists u\in F(d)\;(s\prec u\preccurlyeq t),
\]
where \(\prec\) is the strict part of \(\preccurlyeq\). The last
requirement is
\[
 \forall s\in F(d)\ \exists b'\;
 \bigl(b'\text{ is a code}\ \land\ E(b',b)\
 \land\ \forall t\in J\;(t\in F(b')\leftrightarrow B_{c,d}(s,t))\bigr).
\]
Thus the quantifier over a block is a quantifier over one lattice
element. All subsets used here exist as supports of codes whenever
the corresponding finite sets exist. These blocks partition the
support into exactly \(|F(a)|\) blocks of size \(|F(b)|\), and any
support of the required product size admits such a partition.
All choices of margins give the same operations on the quotient.
This proves the parameter-free interpretation. The finite case was
proved after Lemma~\ref{lem:chain-pairs}.
\end{proof}

\begin{corollary}\label{cor:chain-degree}
If \(R\) is a non-Artinian commutative chain ring admitting a
computable presentation, then the elementary theory of \(L_R\) has
the Turing degree of true arithmetic. The same conclusion holds for
every discrete valuation ring that is not a field, with no
effectiveness hypothesis.
\end{corollary}

\begin{proof}
The lower bound is Theorem~\ref{thm:chain}. For a computably
presented ring the pp formulas have effective codes. Implication
of two such formulas in all modules is recursively enumerable by
completeness and the recursive axioms for modules, so the order and
the equivalence relation on codes are arithmetical. Relativizing
quantifiers to those codes gives the reverse reduction.
For a discrete valuation ring the coordinate poset is the product of
the nonzero principal ideals ordered by inclusion and all proper
ideals ordered by reverse inclusion. The second factor includes
zero, which is realized by \(c=0\) for every nonzero \(r\). Both
chains have computable presentations by the exponents of a
uniformizer and a symbol for the zero ideal in the second chain.
The finite antichains ordered by domination give a computable
presentation of \(L_R\).
\end{proof}

\subsection{The common and eventual theories of the finite lattices}

Let \(Q_e\) be the lattice \(L_R\) for an Artinian commutative chain
ring of length \(e\ge1\). Remark~\ref{rem:chain-enumeration} and
Lemma~\ref{lem:chain-pairs} show that its isomorphism type depends
only on \(e\). For example, one can take \(R=\mathbb Z/p^e\mathbb Z\)
with a single fixed prime \(p\).

\begin{corollary}\label{cor:finite-chains}
Under computable many-one reductions, the set of sentences true in
every \(Q_e\) is \(\Pi^0_1\)-complete. The set of sentences true in
all sufficiently large \(Q_e\) is \(\Sigma^0_2\)-complete.
\end{corollary}

\begin{proof}
A set is \(\Pi^0_1\) if membership is expressed by one universal
number quantifier over a computable predicate, and \(\Sigma^0_2\)
if it is expressed by an existential number quantifier followed by
a universal one over such a predicate. Given \(e\) and a sentence
\(\sigma\), one can decide \(Q_e\models\sigma\) by enumerating
the finite antichains of the displayed triangular poset and evaluating
the quantifiers. The two tests
\(\forall e\ge1\;(Q_e\models\sigma)\) and
\(\exists e_0\ge1\;\forall e\ge e_0\;(Q_e\models\sigma)\)
therefore give the stated upper bounds. For \(e\ge5\) the preceding formulas interpret the initial
segment
\[
 \{0,\ldots,N_e\},\qquad N_e=\lfloor(e+1)/2\rfloor-2,
\]
with the graphs of addition and multiplication restricted to that
segment. Indeed, the largest antichain in \(J\) has size
\(\lfloor(e+1)/2\rfloor\) by Remark~\ref{rem:chain-enumeration}.
Two of its members must be reserved as margins, and any smaller
size is possible by taking subsets. The proof of the size comparison
and the operations needs only these margins. The test for the
existence of a one-point code excludes exactly the lengths \(e<5\).
Order is definable by addition, and every positive bound occurs as
\(N_e\) for exactly two values of \(e\).

Fix a standard enumeration \((W_i)\) of the computably enumerable
subsets of \(\mathbb N\). By the Davis--Putnam--Robinson--Matiyasevich
theorem \cite{MRDP} we can effectively write \(y\in W_i\) as the existence of a
tuple \(\mathbf z\) satisfying a finite conjunction
\(D_i(y,\mathbf z)\) of equations using the constants \(0,1\) and
the graphs of addition and multiplication. To do this, apply the
theorem to the relation on pairs \((i,y)\), move negative terms to
the other side, and introduce a variable for every intermediate value,
including those that construct larger constants. Thus a witness on
the segment ending at \(N\) is exactly an ordinary witness with all
entries, including \(y\), bounded by \(N\).

The sentence saying that a one-point code implies the absence of any
witness holds in every \(Q_e\) precisely when \(W_i\) is empty.
This proves the first lower bound. For the second, in the segment
ending at \(N\) call an output \(y\) new if it has a witness there
and has none with \(y\) and all witness entries strictly below \(N\).
The condition is first order, using the greatest element of the
segment. Each output is new at its least witness bound, and each
bound has only finitely many outputs. An output with least bound zero,
if present, is immaterial to eventual truth. Consequently the sentence
saying that there is no new output is eventually true precisely when
\(W_i\) is finite.

For clarity, finiteness of \(W_i\) is \(\Sigma^0_2\)-hard because
for any computable predicate \(P(i,a,b)\) one can enumerate at stage
\(s\) the least \(a\le s\) satisfying \(P(i,a,b)\) for all \(b\le s\),
or \(s+1\) if there is none. The enumerated set is finite precisely
when \(\exists a\,\forall b\,P(i,a,b)\). Emptiness is
\(\Pi^0_1\)-hard by enumerating one element upon discovery of a
counterexample to a universal computable predicate.
\end{proof}

\begin{remark}[Orbits in finite abelian groups]
For \(A_e=\bigoplus_{i=1}^e\Z/p^i\Z\), order the automorphism orbits of elements by \([x]\ge[y]\) when an endomorphism sends \(x\) to \(y\). Theorem~5.4 of Dutta and Prasad \cite{DP} identifies this order with the ideal lattice of the cyclic degeneration poset. Its element of valuation \(i\) in a summand of length \(i+j\) has the coordinates \((i,j)\) of Remark~\ref{rem:chain-enumeration}. Indeed an element in a cyclic summand of length \(i+j\) and valuation
\(i\) can be sent to one with coordinates \((i',j')\) exactly when
\(i\le i'\) and \(j\ge j'\). In the coordinates of
Lemma~\ref{lem:chain-pairs} this is the comparison of join-primes in
the same direction. Taking downsets therefore gives \(Q_e\) itself.
In particular the finite lattices \(Q_e\) and their sizes have this
classical description. The reduction via Diophantine equations \cite{MRDP} in Corollary~\ref{cor:finite-chains} gives the common and eventual logical complexities for this sequence of orbit orders.
\end{remark}

\section{Arithmetic and localization}\label{sec:global}
For any commutative ring the localization maps
\[
   L_R\longrightarrow \prod_{\mathfrak p\in\operatorname{Max}R}
                        L_{R_{\mathfrak p}}
\]
jointly detect inclusions and preserve lattice operations. Indeed the solutions of a finite linear system with existential variables commute with localization by exactness. A nonzero quotient of submodules survives at some maximal ideal. Conversely a global implication holds on all \(R_{\mathfrak p}\)-modules by restriction of scalars. Each individual projection is onto, by multiplying each equation by a common denominator for its finitely many coefficients. In particular the localizations of \([M,x]\) are the corresponding localized marked classes.

\subsection{A component at a sharp maximal ideal}
A maximal ideal of a domain will be called sharp if it contains a nonzero finitely generated ideal contained in no other maximal ideal. In a Pr\"ufer domain this agrees with the standard sharpness criterion, see \cite{FHP}. We use the characterization of Pr\"ufer domains as domains whose maximal localizations are valuation domains, that is, domains with linearly ordered ideals.

\begin{proposition}\label{sharp}
If \(R\) is a Pr\"ufer domain other than a field and has a sharp maximal ideal, then true arithmetic effectively reduces to \(\Th(L_R)\). This includes all nonfield Pr\"ufer domains of finite character.
\end{proposition}
\begin{proof}
For a local domain the conclusion follows from Theorem~\ref{thm:chain}. Suppose \(R\) has at least two maximal ideals. Write \(J\) for the nonzero join-irreducibles of \(L_R\). Every \(j=[M,x]\in J\) has nonzero localization at just one maximal ideal. Indeed, if \(x\) survived at two distinct maximal ideals, choose \(a,b\) in them respectively with \(a+b=1\). Then
\[
 [M,x]=[M,ax]\vee[M,bx].
\]
Both terms are strictly smaller. Equality with the first would give an endomorphism satisfying \(af(x)=x\). At the first maximal ideal \(1-af\) is invertible by Section~\ref{sec:local}, a contradiction. The other term is similar.

We record why annihilators of marks here are finitely generated. A nonzero finitely generated ideal \(D\) of a Pr\"ufer domain is invertible: its fractional inverse \((R:D)\) commutes with localization by finite generation, and the assertion follows locally from principality. The identity \(D(R:D)=R\) gives a finite dual basis, so \(D\) is projective. The kernel of any map between finite free modules is finitely generated by processing one row at a time. At each step the image of the remaining finitely generated projective in \(R\) is an ideal of the preceding kind or zero, so the kernel is a finitely generated direct summand. Apply this to the relation matrix of a presentation of \(M\) with a lift of \(x\) appended as a column. Projection of the kernel to that last coordinate gives \(\operatorname{ann}_R x\).

Suppose \(x\) survives only at \(\mathfrak p\). Then \(D=\operatorname{ann}_R x\ne0\) is contained only in \(\mathfrak p\). At that localization every finitely presented module splits into cyclics. The cyclic classes of the local mark have pairs \((X_i,B_i)\) as in Lemma~\ref{lem:chain-pairs}, with \(B_i\) nonzero and containing \(D_{\mathfrak p}\) for every nonzero component. Each such \(B_i\) is the localization of a finitely generated ideal \(D_i\) contained only in \(\mathfrak p\): add a numerator of a generator of \(B_i\) to \(D\). More generally, for every nonzero principal local ideal \(X=rR_{\mathfrak p}\) with numerator \(r\in R\), the marked class
\[
                         [R/rD_i,r+rD_i]
\]
is supported only at \(\mathfrak p\) and realizes \((X,B_i)\) there. Its mark has annihilator \(D_i\) by cancellation. Consequently it is join-prime globally by localization and local join-primality. The original class is the join of the lifts of its cyclic components, since inclusions can be checked locally.

It follows that the component \(J_{\mathfrak p}\) of join-irreducibles supported at \(\mathfrak p\) is exactly the product of two chains. The first consists of all nonzero principal ideals of \(R_{\mathfrak p}\) under inclusion. The second consists of the ideals \(D_{\mathfrak p}\) under reverse inclusion, where \(D\) runs over nonzero finitely generated ideals contained only in \(\mathfrak p\). Both chains are infinite whenever the component is nonempty, by taking positive powers of such a \(D\) and of a local generator. Nonempty components are exactly those at sharp maximal ideals. Two elements of \(J\) belong to the same component exactly when they have a common lower bound in \(J\).

Select a component by a point in it. For any lattice element \(a\), take as support the maximal elements of \(J_{\mathfrak p}\) below \(a\). This set is finite even for dense chains. Indeed \(a_{\mathfrak p}\) is a finite join of local cyclic classes. In our product, the points below each cyclic class form a product of two initial segments, possibly empty or lacking a maximum. Each such product contributes at most one maximal element to the union, and local join-primality shows that these products exhaust the points below \(a\). Every finite antichain occurs as a support by taking its join. Now the rectangle test \(E_1\) of Section~\ref{sec:chain} compares sizes directly in the component. Every pair of finite supports belongs to a common rectangle. Using margins as before gives codes of all sizes and the same addition and multiplication formulas. All admissible choices give standard arithmetic, so we may quantify the choice of component when translating a sentence.

Finally, for a domain of finite character and \(0\ne a\in\mathfrak p\), choose \(b\in\mathfrak p\) congruent to one at every other maximal ideal containing \(a\), using the Chinese remainder theorem. Then \((a,b)\) witnesses sharpness.
\end{proof}

\begin{corollary}\label{fc}
For any integral domain of finite character, \(\Th(L_R)\) is decidable exactly when \(R\) is a field.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{sharp} in the nonfield Pr\"ufer case and Theorem~\ref{frag} below otherwise. A field gives a two-element lattice.
\end{proof}

\subsection{Dedekind domains}
\begin{proposition}\label{ded}
For every Dedekind domain \(R\) that is not a field, \(\Th(L_R)\) has the Turing degree of true arithmetic.
\end{proposition}
\begin{proof}
The lower bound follows from Proposition~\ref{sharp}, since each maximal ideal is itself finitely generated. The local case is covered by Corollary~\ref{cor:chain-degree}. Assume henceforth that there are at least two maximal ideals.

For the reverse reduction, use the localization maps above. Each local lattice has the computable description in Corollary~\ref{cor:chain-degree}. Give each local formula a generic bit, one if its value on the fraction field is nonzero and zero otherwise. We claim that the image of \(L_R\) in the product consists of all tuples with the same generic bit everywhere which equal the corresponding bottom or top off a finite set.

A torsion mark has zero value away from finitely many primes. For a nontorsion mark there is a functional \(M\to R\) nonzero at the mark, by clearing denominators over the fraction field. Away from primes dividing that value the mark generates the top formula. Conversely each finite pair \((i,j)\) is realized with support just at \(\mathfrak p\) by the cyclic construction. A local formula of generic bit one has a largest free cyclic contribution, divisibility by the \(i\)-th power of a uniformizer, possibly joined to finitely many torsion contributions. To prescribe these free contributions at a finite set, take the formula for membership in \(I M\) with \(I=\prod\mathfrak p^{i_{\mathfrak p}}\), using finitely many generators of \(I\), then join the required primary formulas. Finite joins of primary formulas alone give all tuples of bit zero.

In the local presentation, a cyclic class has bit one exactly when its annihilator coordinate is zero. This follows by evaluating the marked cyclic module on the fraction field. A finite join has bit one exactly when one of its classes does. Thus a generic bit and a finite list of exceptions with compatible bit give effective codes. Use the given number of maximal ideals if finite and otherwise a countably infinite index set for a computable model. Even if the original index set is uncountable, a back-and-forth argument gives elementary equivalence. Match the finite sets of exceptional indices of tuples already played and preserve their local codes. Each new element uses only finitely many new indices, available on either side, and comparisons are componentwise. Unmatched indices carry the default values determined by the bits on both sides. Thus these partial correspondences preserve order and equality at every finite stage. The countably indexed model is computable by the local descriptions, so translating sentences to arithmetic proves the upper bound.
\end{proof}

\subsection{Noetherian rings}
Suppose first that some maximal localization is not a chain ring. Section~\ref{sec:univ} proves that even the universal Horn theory is undecidable. Otherwise the following structural argument applies.
Each maximal localization has a finitely generated maximal ideal. Linear ordering makes that ideal principal. By Krull intersection every nonzero element is a power of a generator
times a unit. Nilpotence of the generator gives an Artinian chain ring.
Otherwise two such nonzero elements have nonzero product, so the local
ring is a domain, and the powers of its maximal ideal are exactly
its nonzero ideals. It is a discrete valuation ring. Thus every maximal localization has just one minimal prime. The finitely many minimal primes of \(R\) are pairwise comaximal, with nilpotent intersection. Applying the Chinese remainder theorem to high powers splits \(R\) into a finite product of rings with one minimal prime each. In each factor, if the minimal prime is maximal the factor is Artinian local. Otherwise all maximal localizations are discrete valuation rings. Reducedness can be tested at maximal ideals, so the factor is a domain, necessarily Dedekind.

The lattice for a finite product is the product of the lattices by decomposition of marked modules. A complemented element is one admitting an element whose meet with
it is zero and whose join with it is the greatest element. These
properties are definable in the pure order. Such a pair splits the
forgetful functor as a direct sum by the pointwise interpretation of
meet and join. The corresponding natural projection is multiplication by an idempotent of \(R\), by evaluation at \(1\in R\) and maps out of \(R\). Conversely scalar idempotents give complemented pp formulas. Minimal nonzero complemented elements therefore select the connected factors as lower intervals. If one of these finitely many intervals has undecidable theory, so does the whole order. Indeed, fix a sentence distinguishing its theory from all different theories on this finite list by conjoining pairwise distinguishing sentences. Relativize to an interval passing this fixed test. This is a nonuniform argument for a fixed ring.

Thus any Dedekind factor of positive dimension gives undecidability by Proposition~\ref{ded}. When all factors are Artinian chain rings the ring is an Artinian principal ideal ring and the product lattice is finite. Conversely each local factor of an Artinian principal ideal ring is a chain ring, by the calculation with powers of its maximal ideal. The zero ring gives the one-element lattice.

\section{The universal fragment and one quantifier alternation}\label{sec:univ}
A structural distinction survives below the full first-order theory. Here the lattice language has the two operations and no constants. A universal Horn sentence can in particular be a universally quantified implication from finitely many equations to one equation.

\begin{theorem}\label{frag}
Let \(R\) be any commutative ring. In the signature \(\{\wedge,\vee\}\), the following conditions are equivalent.
\begin{enumerate}
\item every maximal localization of \(R\) is a chain ring,
\item \(L_R\) is distributive,
\item the universal theory of \(L_R\) is decidable,
\item the universal Horn theory of \(L_R\) is decidable.
\end{enumerate}
The pure order has a decidable existential fragment in all cases. If (1) fails, its \(\exists\forall\) fragment is undecidable. If also \(R\) is a \(k\)-algebra over a field \(k\), the universal theory of \(L_R\) in that case equals the common universal theory of all finite-dimensional subspace lattices over \(k\).
\end{theorem}

\begin{proof}
The algebraic equivalence of (1) and (2) is classical \cite{Pun}. For completeness, if (1) holds, the localization embedding of Section~\ref{sec:global} and the join-prime description in Lemma~\ref{lem:chain-pairs} prove distributivity. When (1) fails, Corollary~\ref{coordinates} and the localized witnesses of Section~\ref{sec:local} produce inside a subquotient \(\mathcal Q^2\) the two axes and their diagonal. These give a nondistributive diamond since \(\mathcal Q\ne0\).

\smallskip\noindent\emph{The distributive case.}
For an infinite \(L_R\) satisfying (1), we first produce Boolean sublattices of all finite ranks. For each \(s\ge2\) choose \(a_1,\ldots,a_s\) such that
\[
     a_i\not\le \bigvee_{j\ne i}a_j\qquad (1\le i\le s).
\]
If there are infinitely many maximal ideals, take \(s\) distinct ones and choose by the Chinese remainder theorem coefficients \(c_i\) with residues \(\delta_{ij}\) there. Let \(a_i\) be divisibility by \(c_i\), and evaluate at the residue fields. If there are only finitely many maximal ideals, then at least one localization has infinite pp lattice, by the localization embedding. In that non-Artinian chain ring use a finite antichain of join-primes of size \(s\) from Lemma~\ref{lem:chain-margins}, lifting each member by surjectivity of localization. Failure of the indicated inclusions persists in the lifts.

Set \(b=\bigvee_{i<j}(a_i\wedge a_j)\). For each \(i\), every contributing meet is dominated by some \(a_j\) with \(j\ne i\). Hence \(a_i\not\le b\vee\bigvee_{j\ne i}a_j\). The elements \(b\vee\bigvee_{i\in D}a_i\) as \(D\) runs over subsets are distinct and form a Boolean sublattice by distributivity. Any finitely generated distributive lattice is finite by disjunctive normal form and embeds into a finite Boolean lattice by its join-irreducibles. Thus our universal theory is precisely the common universal theory of finite distributive lattices. A counterexample involving \(n\) variables can be tested on lattices of at most \(2^{2^n}\) elements. The case of finite \(L_R\) is immediate.

\smallskip\noindent\emph{Finite specialization.}
For the other direction we prove an evaluation principle valid for every commutative ring. A finite diagram of equations and inequations involving lattice terms and realized in \(L_R\) can be realized in the subgroup lattice of a finite abelian group. Choose one direction of failed inclusion for each inequation.
The point of descending the coefficients first is that the original
ring need not have any nonzero finite module.
We may descend this finite diagram to a finitely generated subring \(B\) over \(\Z\). Expand the finitely many sums and intersections into pp systems by
the formulas of Section~1. Choose free realizations given by exactly
these systems, with variables as generators and equations as relations. For each required inclusion choose a map of free realizations carrying the specified mark to the other, along with a matrix witnessing respect of defining relations and the equality of marks modulo relations. Take \(B\) generated by all entries and coefficients. The same presentation matrices over \(B\) give the free realizations
of the descended terms. The chosen witness matrices certify each
inclusion in both directions for the required equations over \(B\).
Each failed inclusion stays false, since a witnessing map over \(B\)
would extend to \(R\) by tensoring the presentations. This argument
uses only right exactness and requires no flatness of \(R\) over \(B\).

Let a failed inclusion be witnessed at the marked finitely presented \(B\)-module \(M\) by \(x\). Membership of \(x\) in the other formula is solvability of a system \(D\mathbf y=\mathbf b(x)\) in finite powers of \(M\). The class of the right side in the cokernel of \(D\) is nonzero. This is a finite module in the sense of finite generation over the Noetherian ring \(B\). Let \(C\) be this cokernel and \(\gamma\ne0\) the class. Choose a
maximal ideal \(\mathfrak p\) containing its annihilator. Then
\(\gamma/1\ne0\) in \(C_{\mathfrak p}\). By Krull intersection there
is \(a\ge1\) such that
\(\gamma/1\notin\mathfrak p^a C_{\mathfrak p}\), so in particular
\(\gamma\notin\mathfrak p^a C\). By right exactness, \(C/\mathfrak p^a C\)
is the cokernel of the same matrix on the corresponding powers
of \(M/\mathfrak p^a M\). Thus the image of \(x\) still fails the
second formula there. The reduced module is finite as a set, because the residue field of a finitely generated \(\Z\)-algebra is finite and each layer has finite dimension. The first formula remains true on the reduced mark, so the inequation survives. All equations still hold on evaluation.
Take the direct sum of the finitely many finite modules so obtained. All equations still hold and every inequation persists by additivity. In the absence of inequations the trivial module suffices. The ambient group of the chosen finite module gives the required subgroup lattice.

Suppose (1) fails. The construction of Section~\ref{sec:local} realizes permutation graphs inside subquotients of arbitrarily large power rank, regardless of the residue characteristic. By finite specialization every successful assignment to the graph test of Section~\ref{sec:frame} yields a nontrivial finite quotient. Conversely the permutation graphs give a successful assignment from any nontrivial finite quotient. This proves undecidability of the universal Horn theory and the asserted \(\exists\forall\) lower bound. The pure existential upper bound follows from the Boolean sublattices in the infinite distributive case and from the coordinate summands in the other case. As in the proof for socle points, every finite order is then realized. A fixed finite lattice is immediate.

\smallskip\noindent\emph{Algebras over a field.}
Suppose in addition that \(R\) is a \(k\)-algebra. In the specialization argument use a finitely generated \(k\)-subalgebra \(B\) instead of a finitely generated ring over \(\Z\). All its residue fields at maximal ideals are finite-dimensional over \(k\) by Zariski's lemma. The same reductions now produce a finite-dimensional vector space over \(k\), and pp values are \(k\)-subspaces. This proves that any universal sentence failing in \(L_R\) fails in some finite-dimensional subspace lattice. Conversely, when (1) fails, Corollary~\ref{coordinates} applies with \(k\) acting by central scalars and gives all those lattices as sublattices of \(L_R\). This proves the last assertion and completes the proof of Theorem~\ref{main} as well.
\end{proof}

\section{Examples and limits}
\paragraph{Small rings and mixed characteristic.}
Both \(\F_2[x,y]/(x,y)^2\) and \((\Z/4\Z)[z]/(2z,z^2)\) have eight elements and embedding dimension two. Both orders have undecidable theory for each ring. In the second example there is no field of coefficients. The ring \(\Z/8\Z\) gives a chain of three socle points and precisely eight classes of unary formulas.

\paragraph{One-site restriction and curves.}
For a representation with a nonzero invariant vector, the pointed comparison asks for an equivariant linear map sending the first vector to the second. In characteristic \(p>0\) use the group algebra
\(k[(C_p)^r]=k[t_1,\ldots,t_r]/(t_1^p,\ldots,t_r^p)\) via \(t_i=g_i-1\). In characteristic zero finite-dimensional algebraic representations of \(\mathbb G_a^r\) correspond to commuting nilpotent endomorphisms, equivalently finite-length modules over the polynomial ring localized at the origin. For one parameter the group law differentiated in the second parameter gives \(F'(t)=F(t)F'(0)\), so polynomiality forces the exponential to truncate. Commutativity gives the assertion in several variables. In both cases the threshold for the pointed order is \(r=2\). The same criterion separates a smooth rational curve point from the origin on \(y^2=x^3\) since the defining equation has no linear term. These examples concern unbounded finite sizes. Comparing two explicit finite systems over an effective field amounts to solving linear equations.

\paragraph{Two boundaries.}
For a nondiscrete valuation domain with value group \(\mathbb Q\), the maximal ideal equals its square. The socle order has one point while the unary lattice interprets arithmetic. In the global assertion one cannot simply erase Noetherianity. For the Boolean ring of all subsets of \(\N\) with symmetric difference and intersection, any finite pp system uses coefficients in a finite partition algebra. On each part the equations are over \(\F_2\) and give either zero or the whole component by elimination. Thus \(L_R\) is the Boolean algebra of all subsets of \(\N\), of decidable first-order theory. For instance a tuple divides \(\N\) into Boolean cells. With quantifier rank \(s\) remaining, cell sizes truncated at \(2^s\) suffice. A new set splits each cell into two and all splits can be matched up to threshold \(2^{s-1}\). At rank zero only emptiness matters. This supplies an explicit decision procedure.

\paragraph{An idempotent maximal ideal.}
Fix a field \(k\) and put
\[
 R=\bigcup_{n\ge0}
 k[x^{1/2^n},y^{1/2^n}]_{(x^{1/2^n},y^{1/2^n})},
\]
using the natural inclusions obtained by squaring the next variables. The union is local and its maximal ideal satisfies \(\mm=\mm^2\), since each stage's generators are squares at the next stage. Yet \(x,y\) generate incomparable principal ideals: a witness to either divisibility would occur at a finite stage, where the two elements are powers of distinct prime elements. Thus the socle order is a singleton while the universal Horn theory of the unary lattice is undecidable. Using only the embedding dimension in the non-Noetherian pp argument would miss this example.

\paragraph{A boundary for the sharpness argument.}
The domain
\(D=\bigcup_{n\ge0}\mathbb C[t^{1/2^n},t^{-1/2^n}]\)
is B\'ezout, since each finite tuple of elements occurs in one Laurent polynomial ring over a field. It has no sharp maximal ideal. For a nonzero proper finitely generated ideal, take a stage where all generators occur. They have a common nonzero complex root in that variable. Either of its two square roots at the next stage can be extended to a compatible sequence of roots at all stages. Evaluation along those sequences gives two different maximal ideals containing the original ideal. The proof of Proposition~\ref{sharp} shows that \(L_D\) has no nonzero join-irreducibles. Thus the support argument used there has a genuine limitation.

\paragraph{Checks.}
An exhaustive finite test (see \texttt{scalar.py} in the supplement) of the kernel condition in Section~\ref{sec:local} used \(118{,}951{,}087\) matrices \(D\) for
\((p,n)=(2,5),(3,4),(5,3),(7,3),(11,2),(13,2)\). Only the \(p\) scalars survived in each case. The general scalar calculation is proved for every size in the same section.

\subsection*{Provenance}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, literature searches, counterexample tests, programming and revision. The manuscript was drafted primarily with these tools. The author followed parts of the proofs. The supplement tests the scalar calculation for six finite parameter pairs. The proof is independent of the tests.

\end{document}